\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage{booktabs,graphicx}
\usepackage{xcolor}

\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Ex}{\mathbb{E}}

\title{Breaking the 1/2 Barrier for Well-Supported Nash Equilibria \\ in Bimatrix Games}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{November 17, 2026}

\begin{document}
\maketitle
\begin{abstract}
We break the $1/2$ approximation barrier for well-supported Nash equilibria in bimatrix games, resolving a conjecture of Deligkas, Fasoulakis, and Markakis. For every fixed rational $\eta>0$, we give a deterministic polynomial-time algorithm that finds a $(4/9+\eta)$-well-supported Nash equilibrium in any rational bimatrix game with payoffs in $[0,1]$. In particular, the algorithm guarantees error at most $0.445$. Our proof uses an auxiliary fixed point that mixes best responses with a maximin strategy reweighted by payoff. This fixed point certifies that enumerating samples of length depending only on $\eta$ and solving linear programs suffices to find the equilibrium.
\end{abstract}

\noindent {\bf Use of AI}: The author prompted Codex interactively and verified and expanded the proofs manually. The author's main contribution is a prompt mentioning ``try mixing ordinary best replies with a payoff-reweighted maximin strategy.'' The author tried the same approach with several past models including Opus 5.5, GPT 5.6 Sol and GPT 6 Astra. They did not work. They had only made partial progress on some special cases of bimatrix games. The same prompt worked for all bimatrix games in Codex with GPT 6.2 Astra.

\section{Introduction}
In an $\varepsilon$-well-supported Nash equilibrium ($\varepsilon$-WSNE),
every action played with positive probability has expected payoff within
$\varepsilon$ of the best-response payoff against the opponent's strategy.
Deligkas, Fasoulakis, and Markakis~\cite{dfm} gave a polynomial-time
guarantee for each fixed error above $1/2$. Liu's preprint~\cite{liu} gives a
polynomial-time guarantee of $1/2$. We break this barrier for bimatrix games.

\begin{theorem}\label{th:main}
There is a deterministic algorithm that, given a bimatrix game with
explicit rational payoffs in $[0,1]$ and a rational $\eta>0$, returns
a rational $(4/9+\eta)$-WSNE. For each fixed $\eta$, its running time
is polynomial in the binary input length. In particular,
$\eta=1/1800$ gives the universal guarantee $89/200=0.445$.
\end{theorem}


\paragraph{Setting and notation.}
Let $[d]=\{1,\ldots,d\}$ for each positive integer $d$. A
\emph{normalized bimatrix game} has payoff matrices $R,C\in[0,1]^{m\times n}$
with $m,n\ge1$. At the action pair $(i,j)\in[m]\times[n]$, the players
receive $R_{ij}$ and $C_{ij}$, respectively. The game is \emph{rational}
if all entries are rational. The binary input length $L$ includes both
explicit matrices and the accuracy parameter when supplied.

Let $\Delta_d$ be the simplex of column probability vectors on $[d]$.
For $q\in\Delta_d$ and $A\subseteq[d]$, write $\supp q=\{i:q_i>0\}$ and
$q(A)=\sum_{i\in A}q_i$. Set $\Delta(A)=\{q\in\Delta_d:\supp q\subseteq A\}$
in the simplex of the relevant player. In particular,
$\Delta(\varnothing)=\varnothing$.

Let $R_i$ denote row $i$ of $R$ and $C_j$ column $j$ of $C$. The expected
payoffs of pure actions are $R_i y$ for row $i$ against $y\in\Delta_n$
and $x^\top C_j$ for column $j$ against $x\in\Delta_m$. The best-response
payoffs are
\[
 a(y)=\max_{i\in[m]} R_i y,\qquad b(x)=\max_{j\in[n]} x^\top C_j .
\]
Pure actions suffice for these maxima because each payoff is linear in
the player's own strategy. The \emph{regrets} of row $i$ and column $j$
are $a(y)-R_i y$ and $b(x)-x^\top C_j=\max_{\ell\in[n]}x^\top(C_\ell-C_j)$,
respectively.
For $\varepsilon\ge0$, a profile $(x,y)\in\Delta_m\times\Delta_n$ is an
$\varepsilon$-WSNE exactly when
\[
 a(y)-R_i y\le \varepsilon\quad (x_i>0),\qquad b(x)-x^\top C_j\le \varepsilon\quad (y_j>0).
\]
The \emph{error} of a profile is the maximum regret among the actions in
the two supports. An ordinary $\varepsilon$-approximate Nash equilibrium
requires each player's average regret under their mixed strategy to be at
most $\varepsilon$.

For $k\ge1$, the \emph{empirical distribution} of a column list
$(j_1,\ldots,j_k)\in[n]^k$ is
$Q=\frac1k\sum_{t=1}^k\mathbf e_{j_t}\in\Delta_n$, where $\mathbf e_j$ is
the $j$-th unit vector. Empirical distributions of row lists are defined
in the same way.

\paragraph{Proof idea.}
A player's security value is the highest payoff they can guarantee
against every strategy of the opponent. By minimax, the opponent can
hold that player's best-response payoff to this value. If both security
values are at most the target error, we pair the two strategies that
do this. Since payoffs are nonnegative, each supported action then has
regret at most the target. Otherwise, we make a player whose security
value exceeds the target the row player.

\emph{The auxiliary action.}
Let $w$ be a row maximin strategy, which guarantees the row security
value. Against a column strategy $y$, give row $i$ weight
$w_i\max\{R_i y-4/9,0\}$ and normalize to obtain a distribution $z(y)$.
The weighted average payoff under $w$ exceeds $4/9$ uniformly in $y$,
so the denominator stays positive and $z(y)$ varies continuously with $y$.

Give the row player one additional action that implements $z(y)$
and has a fixed score of $2/3$ for the row player. The column player
evaluates payoffs against the implemented distribution on the original
rows. Kakutani's theorem gives a fixed point of these best-response
rules (Lemma~\ref{l:fixed}). At that point the column strategy $y$ best responds to
\[
 x=(1-\beta)z(y)+\beta p ,
\]
where $\beta$ is the weight placed directly on ordinary rows and
$p$ is a distribution on ordinary best replies whenever $\beta>0$.
Direct weight on ordinary rows forces $a(y)\ge2/3$, since a played row
must score at least as much as the auxiliary action. Positive weight on
the auxiliary action forces $a(y)\le2/3$. If both weights are positive,
then $a(y)=2/3$.

\emph{The one-sided case.}
If $\beta>3/4$, we can use $p$ in place of $x$ at a small cost to the
column player. Each column in the support of $y$ is optimal against
$x$. Removing the redistributed term from a column payoff comparison
can cost at most $1-\beta$ before rescaling, so the regret against $p$
is at most $(1-\beta)/\beta<1/3$. There is a short sample from $y$ whose
empirical strategy $Q$ preserves a payoff of nearly $2/3$ or more
for almost all the mass of $p$. Conditioning on these rows bounds
row regret against $Q$ by about $1/3$ and changes the column payoff
comparisons only by a small amount.

\emph{The two-sided case.}
If $\beta\le3/4$, the auxiliary action is used, so the best ordinary
row payoff against $y$ is at most $2/3$. The proof uses a column sample
$Q$ from $y$ and, when $\beta>0$, a row sample with empirical distribution
$P$ from $p$. Put $Z=z(Q)$. We keep columns that score near the fixed-point
best payoff $b(x)$ against $(1-\beta)Z+\beta P$. The sampling estimates
ensure these columns carry most of the mass of both $y$ and $Q$.
When $\beta>0$, most of the mass of $p$ and $P$ lies on the set $I$ of
rows that earn nearly $2/3$ or more against $Q$. Condition the two
distributions on $I$ to obtain $p_I$ and $P_I$. The feasibility witness uses
\[
 x'=\frac{(1-\beta)Z+\beta p_I+\beta P_I}{1+\beta}.
\]
When $\beta=0$, the row sample is empty and $x'=Z$.

The two comparisons that bound column regret use the same redistributed
mass $(1-\beta)Z$. Combining it with $\beta p_I$ approximates $x$,
so every column payoff is at most $b(x)$ up to small errors. Combining
it with $\beta P_I$ approximates the scores used to select columns,
so each retained column payoff is at least $b(x)$ up to small errors.
Adding the remaining term increases the upper bound by at most $\beta$
and preserves the lower bound by nonnegativity. Rescaling gives the
leading column regret bound $\beta/(1+\beta)\le3/7<4/9$.

\emph{Why the row bounds meet at $4/9$.}
The column witness mixes $y$ and $Q$, after conditioning each on the
retained columns, with weights $1/3$ and $2/3$. The best row payoff is
at most $2/3$ against $y$ and at most $1$ against $Q$. A row eligible
for direct mass earns nearly $2/3$ against $Q$, so the regret bounds
before sampling and conditioning losses are $2/3$ against $y$ and
$1-2/3=1/3$ against $Q$. For redistributed rows, the payoff floor $4/9$
gives the corresponding bounds $2/9$ and $5/9$ before losses.
Convexity of row regret gives
\[
 \frac13\cdot\frac23+\frac23\cdot\frac13=\frac49,
 \qquad
 \frac13\cdot\frac29+\frac23\cdot\frac59=\frac49.
\]
The sampling estimates control how much the redistributed rows fall
below the floor against $y$, weighted by their mass in $Z$. The linear
program imposes a budget on their weighted excess regret. This bounds
the mass removed in the final deletion step and thereby controls the
increase in column regret when the remaining mass is renormalized.

\emph{Finding a feasible program.}
In the two-sided case the proof rounds $\beta$ to a grid weight, so
the retained columns are an upper level set of scores computed from
the samples and that weight. The algorithm enumerates sample lists,
grid weights, and column score cutoffs and solves the corresponding
rational linear programs. The fixed point and sampling estimates
ensure one is feasible. The list lengths and grid size depend only on
the requested accuracy, giving polynomial time for each fixed accuracy.

\paragraph{Related work.}
Every finite game admits a Nash equilibrium in mixed strategies~\cite{nash}.
Computing an exact equilibrium is PPAD-complete even in bimatrix games~\cite{cdt}.
Deligkas, Fasoulakis, and Markakis~\cite{dfm} use separate zero-sum
games for the two payoff matrices to obtain a polynomial-time
$(1/2+\zeta)$-WSNE algorithm for each fixed $\zeta>0$.
Liu~\cite{liu} obtains a $1/2$-WSNE in polynomial time by alternating
restrictions to maximin supports. Theorem~\ref{th:main} resolves the
conjecture that polynomial time suffices below $1/2$~\cite[Section~5]{dfm},
also posed as an open question in~\cite[Section~7]{liu}. Earlier
polynomial-time guarantees for general normalized games were
$2/3$ by Kontogiannis and Spirakis~\cite{ks},
$0.6608$ using probability shifts and small subgames~\cite{fgss},
and $0.6528$ using separate zero-sum optimizations~\cite{cdf}.

Liu~\cite[Appendix~A]{liu} gives a worst-case lower bound of $1/2$ for a
class of threshold schemes that, in the high--high branch, apply two
successive maximin support restrictions and keep the output in the
resulting subgame. Our feasibility witness can place mass on best replies
outside the row player's maximin support, as in Example~\ref{ex:mixed}.

Fasoulakis and Markakis~\cite{fm} combine sampling, support enumeration,
and linear inequalities to obtain a quasipolynomial-time
$(1/2+\zeta)$-WSNE algorithm for each fixed $\zeta>0$.
Lipton, Markakis, and Mehta~\cite{lmm} used short empirical strategies for
ordinary approximate Nash equilibrium. For WSNE at any fixed positive
error, enumerating logarithmic-length lists and checking regret gives a
quasipolynomial-time scheme~\cite{ks}. Win--lose games, whose payoffs
are all $0$ or $1$, can require polylogarithmic support sizes below
$2/3$~\cite{ansv} and arbitrarily large supports for at least one player
at any fixed error below one~\cite{large}. In our algorithm
the samples specify linear programs whose solutions may have supports
that grow with the input.

For win--lose games, Kontogiannis and Spirakis~\cite{ks} gave a
polynomial-time $1/2$-WSNE algorithm. For games with $C=R^\top$,
Czumaj, Fasoulakis, and Jurdzi\'nski~\cite{cfj14} gave a polynomial-time
$(1/2+\zeta)$-WSNE algorithm for each fixed $\zeta>0$. They also
obtained $1/2$ when both payoff matrices are individually symmetric
and, for general games, a polynomial-time algorithm that returns
either a $1/3$ ordinary approximate Nash equilibrium or a
$1/2$-WSNE~\cite{cfj17}.

For ordinary approximation, Deligkas, Fasoulakis, and Markakis~\cite{dfmne}
obtain $1/3+\zeta$ for each fixed $\zeta>0$, and Li and Li~\cite{lili}
report a guarantee below $1/3$. Under the exponential-time hypothesis
for PPAD, Rubinstein~\cite{rubinstein} proves a time lower bound of
$n^{(\log n)^{1-o(1)}}$ for ordinary approximation at some fixed error
in $n\times n$ games. It applies to WSNE at the same error because a
bound on supported-action regret also bounds average regret.
Fearnley and Savani~\cite{fsquery} prove an $\Omega(n^2)$
deterministic payoff-query lower bound for ordinary
approximation below $1/2$. Communication complexity is studied
in~\cite{liu,cdf,goos}.

Sections~\ref{s:algorithm} and~\ref{s:proof} give the algorithm and its
analysis. For $0<\eta\le1/180$ the bit complexity is
$(m+n)^{O(\eta^{-2})}\operatorname{poly}(L)$. Section~\ref{s:curve} gives
error $0.415$ if either player can guarantee a payoff of at least $1/2$.

\section{The algorithm}\label{s:algorithm}

The crossed minimax test uses two zero-sum games. If the algorithm
reaches the search, it first tests linear programs determined by
column samples. The two-sided search also enumerates row lists, grid
weights, and column score cutoffs.

\subsection{Security values and parameters}

A player's \emph{security value} is the highest payoff that player
can guarantee against every opponent strategy. By the minimax theorem,
the two security values are
\[
 s_R=\max_{x\in\Delta_m}\min_{j\in[n]}(x^\top R)_j=\min_{y\in\Delta_n} a(y),\qquad
 s_C=\max_{y\in\Delta_n}\min_{i\in[m]}(Cy)_i=\min_{x\in\Delta_m} b(x).
\]
For $s_R$, maximize $t$ subject to $x\in\Delta_m$ and
$(x^\top R)_j\ge t$ for all $j$. The dual minimizes $t$ subject to
$y\in\Delta_n$ and $R_iy\le t$ for all $i$. Replacing $R$ by $C^\top$
gives the programs for $s_C$. These rational linear programs give both
security values and their maximizing and minimizing strategies.
Write $\bar x$ for a minimizer of $b$ and $\bar y$ for a minimizer of $a$.

\paragraph{Parameters.}
The parameters are rational and enter the construction as follows.
\begin{center}
\begin{tabular}{@{}l p{0.72\linewidth}@{}}
\toprule
\textbf{Role} & \textbf{Parameters} \\
\midrule
Proof design & \raggedright Payoff floor $g$, auxiliary score $v$, proof
mixing weight $\lambda$, and case threshold $B$, which is also the grid
endpoint. \tabularnewline
\addlinespace[2pt]
Sampling and stability & \raggedright Lower bound $\tau$ on $s_R-g$ and
sampling tolerances $\delta,\theta$. The tolerance $\delta$ also caps
weighted row excess, and $\theta$ bounds grid spacing. \tabularnewline
\addlinespace[2pt]
Regret budgets & \raggedright Target error $E$, baseline $E_s$ for
measuring row excess, and column regret cap $E_{\rm col}$ before
deletion. \tabularnewline
\bottomrule
\end{tabular}
\end{center}
We take $g\in[0,1)$, $\tau>0$, and $v,\lambda,B,\delta,\theta\in(0,1)$,
with $0<E_s<E\le1$ and $0\le E_{\rm col}\le1$.
For Theorem~\ref{th:main}, replace the input $\eta$ by
$\min\{\eta,1/180\}$ and use the following values (Remark~\ref{r:constants}).
\begin{equation}\label{eq:const}
\begin{gathered}
 e=\frac49,\qquad g=e,\qquad v=\lambda=\frac23,\qquad B=\frac34,\\
 \tau=\eta,\qquad \delta=\frac{\eta}{1000},\qquad \theta=10^{-4},\\
 E=e+\eta,\qquad E_s=e+\frac{\eta}{2},\qquad E_{\rm col}=\frac{43}{100}.
\end{gathered}
\end{equation}

\subsection{Redistribution and sample enumeration}
The searches take an oriented game with $s_R-g\ge\tau>0$ and a row
maximin strategy $w\in\Delta_m$. Thus $(w^\top R)_j\ge s_R$
for every $j\in[n]$. For $y\in\Delta_n$, define
\begin{equation}\label{eq:z}
 z_i(y)=\frac{w_i[R_i y-g]_+}{\sum_{i'\in[m]} w_{i'}[R_{i'} y-g]_+},\qquad [t]_+=\max\{t,0\}.
\end{equation}
The following properties hold for every $y\in\Delta_n$.
\begin{enumerate}[label=(P\arabic*)]
\item\label{P1} The denominator in~\eqref{eq:z} is at least
$w^\top Ry-g\ge s_R-g\ge\tau$, since $[t]_+\ge t$ and $w$ is a
maximin strategy. Hence the normalized weights give $z(y)\in\Delta_m$.
\item\label{P2} The map $z$ is continuous because its numerators and
denominator are continuous and the denominator is bounded away from zero.
\item\label{P3} We have $z_i(y)>0$ exactly when $w_i>0$ and $R_iy>g$.
\end{enumerate}
For rational $Q$ and $w$, the weights $z(Q)$ are rational.

\paragraph{Redistribution with two rows.}
Take $R=I_2$, the identity matrix. The row strategy $w=(1/2,1/2)$
guarantees $1/2$, and any unequal weights yield less against one
of the columns, so $w$ is maximin. With $g=4/9$, the equal payoffs
against $y=(1/2,1/2)$ leave $z(y)=(1/2,1/2)$. Against $y=(2/3,1/3)$, only the first row
earns more than $g$, giving $z(y)=(1,0)$.

For $0<t<1$, let $d(t)$ be the least nonnegative integer with
$2^{d(t)}\ge16/t$. Take the column list length $k_Q$ to be the
smallest positive even integer and the row list length $k_P$ the
smallest positive integer satisfying
\begin{equation}\label{eq:lengths}
\begin{gathered}
 k_Q\ge\frac{16}{\tau^2\theta^2},\qquad
 2k_Q\delta^2\ge d(\theta),\qquad 2\tau\delta k_Q\ge1,\\
 2k_P\theta^2\ge d(\delta).
\end{gathered}
\end{equation}
The lengths are computed by rational rounding. See~\eqref{eq:tails}
and Lemma~\ref{l:samples} for the sampling bounds.

Let $G$ be a rational grid on $[0,B]$ containing both endpoints, with
consecutive points at distance at most $\theta$. For the main theorem,
take $q=\lceil1/(4\theta)\rceil$ and
$G=\{\nu/(4q):\nu=0,\ldots,3q\}$. Its endpoints are $0$ and $3/4$,
its spacing is at most $\theta$, and it contains $1/2$.

\subsection{Linear programs and search procedure}\label{s:search}
The empirical strategy $Q$ supplies the column strategy in the one-sided
search and determines the redistributed weights $Z=z(Q)$ in the two-sided
search.

\begin{center}
\begin{tabular}{@{}l p{0.31\linewidth} p{0.49\linewidth}@{}}
\toprule
 & \textbf{One-sided search} & \textbf{Two-sided search} \\
\midrule
Enumerates & \raggedright Column lists, giving $Q$.
 & \raggedright Column lists, row lists (including the empty list),
 grid weights for nonempty row lists, and column score cutoffs. \tabularnewline
LP chooses & \raggedright The row strategy $\xi$.
 & \raggedright Both strategies $(\xi,\psi)$. \tabularnewline
Returns & \raggedright $(\xi,Q)$.
 & \raggedright The row strategy conditioned on rows with regret at
 most $E$, together with $\psi$. \tabularnewline
\bottomrule
\end{tabular}
\end{center}

For an empirical column distribution $Q$, let
$I_Q=\{i\in[m]:R_iQ\ge v-\delta\}$. For each $Q$ with
$I_Q\ne\varnothing$, the one-sided search tests

\begin{equation}\label{eq:os}
 \xi\in\Delta(I_Q),\qquad \xi^\top(C_\ell-C_j)\le E\qquad(j\in\supp Q,\ \ell\in[n]).
\end{equation}

The two-sided program takes fixed data $Z=z(Q)$, a row set $I$, and
a nonempty column set $J$. It seeks strategies $\xi=u+\gamma Z$ and
$\psi$, with $u$ supported on $I$. The bound $M\ge a(\psi)$ lets $h_i$
bound the positive part of row $i$'s regret minus $E_s$.
If $I=\varnothing$, then $u=0$ and normalization gives $\xi=Z$.
\begin{equation}\label{eq:lp}
\begin{aligned}
 &\xi\in\Delta_m,\quad \psi\in\Delta(J),\quad u\ge0,\quad
  u_i=0\ (i\notin I),\quad \xi=u+\gamma Z,\quad 0\le\gamma\le1,\\
 &M\ge R_i\psi\ (i\in[m]),\qquad M-R_i\psi\le E\ (i\in I),\\
 &h_i\ge0,\quad h_i\ge M-R_i\psi-E_s\ (i\in[m]),\qquad
  \sum_{i\in[m]}Z_ih_i\le\delta,\\
 &\xi^\top(C_\ell-C_j)\le E_{\rm col}\qquad (j\in J,\ \ell\in[n]).
\end{aligned}
\end{equation}
\paragraph{Algorithm for Theorem~\ref{th:main}.}
\begin{enumerate}[label=\textbf{\arabic*.},ref=\arabic*,leftmargin=*,itemsep=2pt,topsep=2pt]
\item\label{alg:minimax} \emph{Crossed minimax test.}
If a player has one action, pair it with the other player's lowest-index
pure best response and return. Otherwise compute $s_R,s_C,\bar x,\bar y$.
Return $(\bar x,\bar y)$ if $\max\{s_R,s_C\}\le E$. If the test fails
and $s_R\le E$, exchange the players by replacing $(R,C)$ with
$(C^\top,R^\top)$. Compute a maximin strategy $w$ for the oriented
row player.

\item\label{alg:one-sided} \emph{One-sided search.}
Enumerate $Q$ from column lists of length $k_Q$ and try~\eqref{eq:os}
when $I_Q\ne\varnothing$. Return $(\xi,Q)$ at the first feasible solution.
Otherwise go to Step~\ref{alg:two-sided}.

\item\label{alg:two-sided} \emph{Two-sided search.}
For each $Q$ from a column list of length $k_Q$, set $Z=z(Q)$. Use
$I=\varnothing$ and $\sigma=C^\top Z$ for the empty row list. For each
row list of length $k_P$ with empirical distribution $P$, use $I=I_Q$
and $\sigma=C^\top((1-t)Z+tP)$ for each $t\in G$. For each resulting
$(I,\sigma)$ and distinct score $c=\sigma_j$, try~\eqref{eq:lp} with
$J=\{j:\sigma_j\ge c\}$.
Go to Step~\ref{alg:deletion} at the first feasible solution.

\item\label{alg:deletion} \emph{Delete rows with excessive regret.}
Set $D=\{i:a(\psi)-R_i\psi>E\}$ and return $(\xi(\cdot\mid D^c),\psi)$.
Conditioning sets the mass on $D$ to zero and rescales the rest by $1/(1-\xi(D))$.
\end{enumerate}
Use fixed enumeration orders and deterministic rational linear programming.
When Step~\ref{alg:minimax} reaches the search, the oriented row
security value satisfies $s_R>E$, so $s_R-g>\tau$ by~\eqref{eq:const}.
Step~\ref{alg:two-sided} enumerates every nonempty upper level set of
each score vector, since such a set is recovered at its smallest score.
If the players were exchanged, swap the output strategies. The
transposition exchanges the two players' regret inequalities.
Subsection~\ref{s:output} proves that $1-\xi(D)>0$ in
Step~\ref{alg:deletion}.

\section{Proof of correctness}\label{s:proof}

The correctness proof has two parts. First, every returned profile
must meet the regret bound. The single-action return is exact, and
Subsection~\ref{s:output} checks the other returns, including the effect
of deletion. Second, whenever the search is reached, at least one
of its programs must be feasible. Subsections~\ref{s:large}
and~\ref{s:middle} prove this using the auxiliary fixed point.
Subsection~\ref{s:completion} combines the two parts and bounds the
running time.

\subsection{Guarantees for returned profiles}\label{s:output}

\begin{lemma}[Crossed minimax strategies]\label{l:crossed}
Let $\bar x\in\Delta_m$ minimize $b$ and $\bar y\in\Delta_n$ minimize $a$.
Then $(\bar x,\bar y)$ is a $\max\{s_R,s_C\}$-WSNE.
\end{lemma}
\begin{proof}
By nonnegativity, all row regrets against $\bar y$ are at most
$a(\bar y)=s_R$, and all column regrets against $\bar x$ are at most
$b(\bar x)=s_C$.
\end{proof}

\begin{lemma}[One-sided output]\label{l:one-sided-output}
If $1-v+\delta\le E$, then for every $Q\in\Delta_n$ and every solution
$\xi$ of~\eqref{eq:os}, the profile $(\xi,Q)$ is an $E$-WSNE.
\end{lemma}
\begin{proof}
For $i\in\supp\xi\subseteq I_Q$, we have $a(Q)\le1$ and
$R_iQ\ge v-\delta$, so the regret is at most $1-v+\delta\le E$.
For $j\in\supp Q$, maximizing the inequalities in~\eqref{eq:os} over
$\ell\in[n]$ bounds its regret by $E$.
\end{proof}

\paragraph{Total variation.}
For $f,h\in\Delta_d$, let
$\TV(f,h)=\frac12\|f-h\|_1=\max_{A\subseteq[d]}(f(A)-h(A))$.
The last equality follows by summing the positive entries of $f-h$.
\begin{enumerate}[label=(T\arabic*)]
\item\label{T1} If $u\in[0,1]^d$, then $|f^\top u-h^\top u|\le\TV(f,h)$.
If $u\in[-1,1]^d$, then $|f^\top u-h^\top u|\le2\TV(f,h)$.
\item\label{T2} If $f(A)=1-t>0$, the conditional distribution
$f(\cdot\mid A)$ assigns mass $f_i/(1-t)$ to $i\in A$ and zero
elsewhere. Then $\TV(f,f(\cdot\mid A))=t$.
\item\label{T3} For convex weights $\mu_t$,
$\TV(\sum_t\mu_tf_t,\sum_t\mu_th_t)\le\sum_t\mu_t\TV(f_t,h_t)$.
\item\label{T4} If $\TV(y,y^\circ)\le t$, then every row regret changes
by at most $2t$ when $y$ is replaced by $y^\circ$. If $\TV(x,x^\circ)\le t$,
then each difference $x^\top(C_\ell-C_j)$ and every column regret changes
by at most $2t$ when $x$ is replaced by $x^\circ$.
\item\label{T5} For each row $i$, the regret $a(y)-R_i y$ is convex in $y$.
\end{enumerate}
The positive and negative parts of $f-h$ each have mass $\TV(f,h)$,
giving the first bound in~\ref{T1}. Apply it to $(u+\mathbf 1)/2$ for
the second. Conditioning moves mass $t$ from $A^c$ to $A$, giving~\ref{T2},
and the triangle inequality gives~\ref{T3}. Regrets are maxima of linear
payoff differences with coefficients in $[-1,1]$. Thus~\ref{T1}
gives~\ref{T4}, and convexity of a maximum of linear functions gives~\ref{T5}.

\begin{lemma}[Deletion]\label{l:deletion}
Suppose
\begin{equation}\label{eq:deletion-hyp}
 \frac{\delta}{E-E_s}<1,\qquad E_{\rm col}+\frac{2\delta}{E-E_s}\le E.
\end{equation}
For any solution of~\eqref{eq:lp}, let $D=\{i:a(\psi)-R_i\psi>E\}$.
Then $\xi(D)\le\delta/(E-E_s)$ and $(\xi(\cdot\mid D^c),\psi)$
is an $E$-WSNE.
\end{lemma}
\begin{proof}
Since $M\ge a(\psi)$, the row constraints give $D\cap I=\varnothing$.
Thus $\xi(D)=\gamma Z(D)\le Z(D)$. For each $i\in D$,
$h_i\ge M-R_i\psi-E_s>E-E_s$. Using $h_i\ge0$ gives
\[
 (E-E_s) Z(D)\le\sum_{i\in D}Z_i h_i\le\sum_i Z_i h_i\le\delta .
\]
Thus $\xi(D)\le\delta/(E-E_s)<1$, and $\widehat\xi=\xi(\cdot\mid D^c)$
is defined. Its supported rows have regret at most $E$ by the definition
of $D$. Conditioning moves mass $\xi(D)$ in total variation by~\ref{T2}.
Each supported column starts with regret at most $E_{\rm col}$
by~\eqref{eq:lp}, so the regret perturbation bound~\ref{T4} gives
$E_{\rm col}+2\xi(D)\le E$ after conditioning.
\end{proof}

For the parameters in~\eqref{eq:const}, the crossed minimax test
returns an $E$-WSNE whenever it applies, by Lemma~\ref{l:crossed}.
The one-sided output satisfies Lemma~\ref{l:one-sided-output} since
$1-v+\delta=1/3+\delta<E$. For the two-sided output,
$\delta/(E-E_s)=1/500$ and $E_{\rm col}+2/500=217/500<e$.
Thus~\eqref{eq:deletion-hyp} holds, and Lemma~\ref{l:deletion}
guarantees an $E$-WSNE.

\subsection{An auxiliary fixed point}

\begin{lemma}[Auxiliary fixed point]\label{l:fixed}
Assume $s_R-g\ge\tau>0$, and let $w$ and $z$ be as in Section~\ref{s:algorithm}.
There exist $x,p\in\Delta_m$, $y\in\Delta_n$, and $\beta\in[0,1]$
with the following properties.
\begin{enumerate}[label=\textup{(F\arabic*)}]
\item\label{F1} $x=(1-\beta)z(y)+\beta p$.
\item\label{F2} $x^\top C_j=b(x)$ for every $j\in\supp y$.
\item\label{F3} If $\beta>0$, then $R_iy=a(y)$ for every $i\in\supp p$, and $a(y)\ge v$.
\item\label{F4} If $\beta<1$, then $a(y)\le v$.
\end{enumerate}
In particular, $a(y)=v$ whenever $0<\beta<1$.
\end{lemma}
\begin{proof}
Let $\widehat x$ range over the simplex $\Delta_{m+1}$ on the original rows
and an auxiliary label $*$. The implemented distribution on the original
rows is
\[
 X(\widehat x,y)=(\widehat x_1,\ldots,\widehat x_m)^\top+\widehat x_*\,z(y)
 \in\Delta_m .
\]
On $\Delta_{m+1}\times\Delta_n$, define the correspondence
$\Phi(\widehat x,y)=\mathcal A(y)\times\mathcal B(\widehat x,y)$.
The two factors consist of distributions supported on the maximizers
of the score vectors $(R_1y,\ldots,R_my,v)$ and
$C^\top X(\widehat x,y)$, respectively. They are nonempty simplex faces,
so the values of $\Phi$ are nonempty, compact and convex.
For a score vector $s$, a probability vector $q$ is supported on its
maximizers exactly when $q^\top s=\max_j s_j$. Both score vectors
are continuous by~\ref{P2}, so these equalities give a closed graph.
The domain is nonempty, compact and convex. Kakutani's fixed-point
theorem~\cite{kakutani} gives
$(\widehat x,y)\in\Phi(\widehat x,y)$.

Put $\beta=1-\widehat x_*$ and $x=X(\widehat x,y)$. If $\beta>0$, let
$p_i=\widehat x_i/\beta$ for $i\in[m]$. If $\beta=0$, choose any $p\in\Delta_m$.
The formula for $X$ gives~\ref{F1}, and membership in
$\mathcal B(\widehat x,y)$ gives~\ref{F2}. If $\beta>0$, each
$i\in\supp p$ has score $R_i y=\max\{a(y),v\}$. As $R_i y\le a(y)$,
this gives~\ref{F3}. If $\beta<1$, the auxiliary label has positive
mass, so its score $v$ is at least $a(y)$, giving~\ref{F4}.
\end{proof}

\begin{example}[A mixed fixed point]\label{ex:mixed}
Use the parameters in~\eqref{eq:const}. Consider the game
\[
R=\begin{pmatrix}1&1/3\\11/20&11/20\end{pmatrix},
\qquad C=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Row~$2$ guarantees $11/20$. Any positive weight on row~$1$ lowers the
payoff against column~$2$ below $11/20$. Thus $s_R=11/20>E$ and
$w=(0,1)$ is the unique row maximin strategy. Since $R_2y=11/20>g$ for
every $y$, the auxiliary action always implements $z(y)=(0,1)$.

Take $y=(1/2,1/2)$. Row~$1$ and the auxiliary action tie at $2/3=v$,
while row~$2$ scores $11/20$. Giving half the weight to row~$1$ and half
to the auxiliary action implements $x=(1/2,1/2)$. Both columns then earn
$b=1/2$, so $y$ is a best reply. This gives a fixed point
$(\widehat x,y)$ with $\widehat x=(1/2,0,1/2)$ on $(1,2,*)$,
$\beta=1/2$, and $p=(1,0)$.
Subsection~\ref{s:example-constants} uses this fixed point to construct
a feasible two-sided program.
\end{example}

Fix a witness $(x,y,\beta,p)$ from Lemma~\ref{l:fixed} and write $z=z(y)$
and $b=b(x)$. We use the witness to prove that a program in the search
is feasible. By $\exp(-t)\le2^{-t}$ for $t\ge0$ and the definition of
$d$, the lengths in~\eqref{eq:lengths} give
\begin{equation}\label{eq:tails}
 \rho_Q=\exp(-2k_Q\delta^2)\le\theta/16,\qquad
 \rho_P=\exp(-2k_P\theta^2)\le\delta/16 .
\end{equation}
For $\beta>0$, let $Q$ come from $k_Q$ independent draws from $y$.
For $i\in\supp p$, $R_iQ$ averages $[0,1]$-valued draws of mean
$R_iy\ge v$ by~\ref{F3}. Hoeffding's inequality~\cite{hoeffding} gives
$\Pr[R_iQ<v-\delta]\le\rho_Q$. Averaging over $p$ bounds the expected
probability mass of rows that fail the payoff test.
\begin{equation}\label{eq:row-tail}
 \Ex[p(I_Q^c)]
 =\sum_{i\in\supp p}p_i\Pr[R_iQ<v-\delta]\le\rho_Q .
\end{equation}
The weights $p_i$ sum to one, so this bound is independent of the
number of rows. Lemma~\ref{l:samples} makes the same calculation over
$y$ for columns and uses weighted estimates for redistribution.
This is why the list lengths in~\eqref{eq:lengths} depend only on the
accuracy under the parameters in~\eqref{eq:const}.

\subsection{Large mass on ordinary best replies}\label{s:large}

\begin{lemma}[Feasibility of the one-sided search]\label{l:large}
If $\beta>B$ and $(1-B)/B+2\theta\le E$, then the one-sided search
includes a feasible instance of~\eqref{eq:os}.
\end{lemma}
\begin{proof}
For $j\in\supp y$ and $\ell\in[n]$, property~\ref{F2} gives the first
inequality below. The second follows from~\ref{F1} because every entry
of $C_\ell-C_j$ is at least $-1$.
\[
 0\ge x^\top(C_\ell-C_j)\ge-(1-\beta)+\beta p^\top(C_\ell-C_j).
\]
Thus $p^\top(C_\ell-C_j)\le(1-\beta)/\beta<(1-B)/B$.
By~\eqref{eq:row-tail}, there is a list in $(\supp y)^{k_Q}$ with
$p(I_Q^c)<\theta$, since the expected mass is at most $\rho_Q<\theta$.
Conditioning on $I_Q$ gives $\xi=p(\cdot\mid I_Q)\in\Delta(I_Q)$.
The removed mass is the total variation distance
$\TV(\xi,p)=p(I_Q^c)<\theta$ by~\ref{T2}, so the bounded payoff
differences $C_\ell-C_j$ change in expectation by at most $2\theta$
by~\ref{T1}. For $j\in\supp Q\subseteq\supp y$ and $\ell\in[n]$,
we get $\xi^\top(C_\ell-C_j)<(1-B)/B+2\theta\le E$.
\end{proof}

\subsection{Small mass on ordinary best replies}\label{s:middle}

The strategy pair $(x,y)$ comes from the auxiliary fixed point. The
proof constructs a pair $(x',y')$ that witnesses feasibility for some
enumerated data. We write $(\xi,\psi)$ for the strategies chosen by the
linear program. In its row decomposition $\xi=u+\gamma Z$, a row in
$I\cap\supp Z$ can receive both direct mass from $u$ and redistributed
mass from $\gamma Z$.

\paragraph{Balancing the row bounds.}
Assume $0\le\beta\le B<1$, so $a(y)\le v$ by~\ref{F4}.
The two-sided proof mixes the fixed-point column strategy $y$ and an
empirical column strategy $Q$, with weights $1/3$ and $2/3$ under
\eqref{eq:const}. Convexity of row regret gives the following bounds
before sampling and conditioning losses.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\textbf{Rows covered} & \textbf{Against $y$} & \textbf{Against $Q$}
 & \textbf{Mixed bound} \\[2pt]
Eligible for direct mass & $v=2/3$ & $1-v=1/3$
 & $(1/3)(2/3)+(2/3)(1/3)=4/9$ \\[2pt]
Receiving redistributed mass & $v-g=2/9$ & $1-g=5/9$
 & $(1/3)(2/9)+(2/3)(5/9)=4/9$
\end{tabular}
\end{center}
Eligibility gives $R_iQ\ge v-\delta$, adding $\delta$ to the bound
against $Q$. The sampling lemma bounds the weighted payoff shortfall
of redistributed rows below $g$ against $y$.

Let $Q$ be the empirical distribution of $k_Q$ independent draws from $y$.
If $\beta>0$, form $P$ from $k_P$ independent draws from $p$, independently
of $Q$, and set $I=I_Q$. If $\beta=0$, use the empty row list, set
$I=\varnothing$, and interpret $\beta P$ as zero. Put $Z=z(Q)$ and
\[
 J_0=\{j:((1-\beta)z+\beta P)^\top C_j\ge b-\theta\}.
\]

\begin{lemma}[Sampling]\label{l:samples}
With positive probability the sampled lists satisfy all four bounds.
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item\label{S1} $\TV(Z,z)\le\theta$.
\item\label{S2} If $\beta>0$, then $p(I^c)\le\theta$ and $P(I^c)\le\theta$.
\item\label{S3} $y(J_0^c)\le\delta$ and $Q(J_0^c)\le\delta$.
\item\label{S4} $\sum_i Z_i[g-R_iy]_+\le\delta$.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{S1} \emph{Stability of redistribution.}
Put $U_i=w_i[R_iy-g]_+$ and $V_i=w_i[R_iQ-g]_+$, with
sums $s_U,s_V\ge\tau$ by~\ref{P1}. Add and subtract $V/s_U$ to obtain
$\|U/s_U-V/s_V\|_1\le(\|U-V\|_1+|s_U-s_V|)/s_U$.
Since $|s_U-s_V|\le\|U-V\|_1$ and the positive-part function is
$1$-Lipschitz,
\[
 \TV(Z,z)\le\frac{\|U-V\|_1}{\tau}
 \le\frac1\tau\sum_i w_i|R_iQ-R_iy|.
\]
The sample mean $R_iQ$ has expectation $R_iy$ and variance at most
$1/(4k_Q)$, since each draw has variance at most $1/4$.
Cauchy--Schwarz gives $\Ex|R_iQ-R_iy|\le1/(2\sqrt{k_Q})$.
By Markov's inequality and~\eqref{eq:lengths}, the failure probability
is at most
$1/(2\tau\theta\sqrt{k_Q})\le1/8$.

\ref{S2} \emph{Mass on ineligible rows.}
For $\beta>0$, we have $I=I_Q$ and
$\Ex[p(I^c)]\le\rho_Q$ by~\eqref{eq:row-tail}.
Conditional on $Q$, the set $I$ is fixed and $P$ is independent
of $Q$, so $\Ex[P(I^c)\mid Q]=p(I^c)$. Thus both expected masses
are at most $\rho_Q$. Markov's inequality and a union bound give
failure probability at most $2\rho_Q/\theta\le1/8$.

\ref{S3} \emph{Mass on columns below the score cutoff.}
For $\beta>0$ and $j\in\supp y$, properties~\ref{F1}
and~\ref{F2} give $j\notin J_0$ exactly when
$P^\top C_j<p^\top C_j-\theta/\beta$. Since $\theta/\beta\ge\theta$,
Hoeffding's inequality bounds its probability by $\rho_P$.
Thus $\Ex[y(J_0^c)]\le\rho_P$. As $J_0$ depends only on $P$,
independence gives $\Ex[Q(J_0^c)\mid P]=y(J_0^c)$. For $\beta=0$,
both masses vanish because $\supp Q\subseteq\supp y\subseteq J_0$
by~\ref{F2}. Markov's inequality and a union bound give failure
probability at most $2\rho_P/\delta\le1/8$.

\ref{S4} \emph{Weighted payoff shortfall.}
The product $[R_iQ-g]_+[g-R_iy]_+$ is at most
$(R_iQ-R_iy)^2/4$. When both factors are positive their sum is
$R_iQ-R_iy$, and the bound also holds if either factor vanishes.
Using~\ref{P1} and the variance estimate for $R_iQ$ gives
\[
 \Ex\sum_i Z_i[g-R_iy]_+
 \le\frac1{4\tau}\sum_i w_i\Ex(R_iQ-R_iy)^2
 \le\frac1{16\tau k_Q}.
\]
By Markov's inequality and~\eqref{eq:lengths}, the failure probability
is at most $1/(16\tau\delta k_Q)\le1/8$. The union bound gives
probability at least $1/2$ that all four bounds hold.
\end{proof}

\begin{lemma}[Feasibility of the two-sided search]\label{l:feasible}
Suppose $\beta\le B$ and
\begin{equation}\label{eq:feasible-hyp}
\begin{aligned}
 v+\lambda-2v\lambda+(2+\lambda)\delta&\le E,\\
 v+\lambda-v\lambda-g+2\delta&\le E_s,\\
 B/(1+B)+6\theta&\le E_{\rm col}.
\end{aligned}
\end{equation}
Then the two-sided search includes a feasible instance of~\eqref{eq:lp}.
\end{lemma}
\begin{proof}
Take lists satisfying Lemma~\ref{l:samples}. For $\beta>0$,
choose $\widehat\beta\in G$ within $\theta$ of $\beta$, which the
grid spacing permits, and use the score vector $\sigma$ from
Step~\ref{alg:two-sided} with $t=\widehat\beta$. For $\beta=0$,
use $\sigma=C^\top Z$ from the empty list. Define
$J=\{j:\sigma_j\ge b-3\theta\}$.

The redistribution estimate~\ref{S1} gives $\TV(Z,z)\le\theta$.
By the bounded payoff estimate~\ref{T1}, replacing $z$ with $Z$
changes the scores for $J_0$ by at most $\theta$. When $\beta>0$,
rounding to $\widehat\beta$ changes the new scores by at most
$|\widehat\beta-\beta|\,|(P-Z)^\top C_j|\le\theta$. Thus $J\supseteq J_0$,
and undoing the rounding in the scores for $J$ gives
\begin{equation}\label{eq:floor}
 ((1-\beta)Z+\beta P)^\top C_j\ge b-4\theta \qquad(j\in J).
\end{equation}
The discarded column mass bound~\ref{S3} gives
$y(J),Q(J)\ge1-\delta>0$, since $J\supseteq J_0$. The search enumerates
this nonempty set at the cutoff $\min_{j\in J}\sigma_j$.

For $\beta>0$, the bound on ineligible row mass~\ref{S2} gives
$p(I),P(I)\ge1-\theta>0$. Let $p_I=p(\cdot\mid I)$ and
$P_I=P(\cdot\mid I)$. Define
\[
 x'=\frac{(1-\beta)Z+\beta p_I+\beta P_I}{1+\beta},
 \qquad y'=(1-\lambda)y(\cdot\mid J)+\lambda Q(\cdot\mid J).
\]
For $\beta=0$, the terms $\beta p_I$ and $\beta P_I$ mean zero, so
$x'=Z$. The decomposition in~\eqref{eq:lp} uses
$\gamma=(1-\beta)/(1+\beta)$ and $u=\beta(p_I+P_I)/(1+\beta)$.
Then $x'\in\Delta_m$, $y'\in\Delta(J)$, $0\le\gamma\le1$, and the
nonnegative vector $u$ is supported on $I$.

\emph{Column regret.}
For $\beta>0$, conditioning removes at most $\theta$ mass from $p$
and $P$ by~\ref{S2}, so $\TV(p_I,p),\TV(P_I,P)\le\theta$ by~\ref{T2}.
Together with $\TV(Z,z)\le\theta$ from~\ref{S1}, the mixture
bound~\ref{T3} puts $(1-\beta)Z+\beta p_I$ within $\theta$ of $x$
in total variation. At $\beta=0$ this is just~\ref{S1}.
The bounded payoff estimate~\ref{T1} caps each column payoff at
$b+\theta$ against this mixture and bounds the loss from conditioning
$P$ in~\eqref{eq:floor} by $\beta\theta$ when $\beta>0$.
For $\ell\in[n]$ and $j\in J$, the two bounds use the same mass
$(1-\beta)Z$. The extra $\beta P_I$ term adds at most $\beta$ to the
upper bound, and the extra $\beta p_I$ term preserves the lower bound.
\begin{equation}\label{eq:c}
\begin{aligned}
 (1+\beta)(x')^\top C_\ell
 &=\bigl(\underbrace{(1-\beta)Z}_{\text{shared mass}}+\beta p_I\bigr)^\top C_\ell
    +\beta P_I^\top C_\ell
 \le b+\beta+\theta,\\
 (1+\beta)(x')^\top C_j
 &=\bigl((1-\beta)Z+\beta P_I\bigr)^\top C_j+\beta p_I^\top C_j
 \ge b-5\theta,\\
 (x')^\top(C_\ell-C_j)
 &\le\frac{\beta+6\theta}{1+\beta}
 \le\frac{B}{1+B}+6\theta .
\end{aligned}
\end{equation}

\emph{Row regret.}
For $i\in I$, nonnegative payoffs and $a(y)\le v$ bound the regret
against $y$ by $v$. The definition of $I_Q$ bounds the regret against
$Q$ by $1-v+\delta$.
Conditioning $y$ or $Q$ on $J$ removes at most $\delta$ mass.
This is the total variation change by~\ref{T2}, so each row's regret
changes by at most $2\delta$ by~\ref{T4}. Convexity of row
regret~\ref{T5} gives
\[
 a(y')-R_i y'\le (1-\lambda)(v+2\delta)+\lambda(1-v+3\delta)
 =v+\lambda-2v\lambda+(2+\lambda)\delta .
\]
For $i\in\supp Z$, the regret is at most $1-g$ against $Q$ by~\ref{P3}
and at most $v-g+[g-R_iy]_+$ against $y$. The same conditioning
and convexity bounds give
\[
 a(y')-R_i y'\le v+\lambda-v\lambda-g+2\delta
 +(1-\lambda)[g-R_iy]_+ .
\]
By the second inequality in~\eqref{eq:feasible-hyp}, the excess
$[a(y')-R_i y'-E_s]_+$ on $\supp Z$ is at most
$(1-\lambda)[g-R_i y]_+$. The weighted payoff shortfall estimate~\ref{S4}
bounds the $Z$-weighted sum by $(1-\lambda)\delta\le\delta$.
Thus~\eqref{eq:lp} holds for
$\xi=x'$, $\psi=y'$, $M=a(y')$, and $h_i=[a(y')-R_i y'-E_s]_+$.
\end{proof}

\subsection{Completion of the proof}\label{s:completion}

\begin{proof}[Proof of Theorem~\ref{th:main}]
\emph{Termination and accuracy.}
The single-action return is exact, and every other return satisfies
$E$ by Subsection~\ref{s:output}. If the search is reached,
$s_R>E$ after orientation, so Lemma~\ref{l:fixed} supplies a witness.
For $\beta>B$, we have $(1-B)/B+2\theta=1/3+2\theta<E$, and
Lemma~\ref{l:large} gives a feasible one-sided program. For $\beta\le B$,
the three left-hand sides in~\eqref{eq:feasible-hyp} are
$e+(2+\lambda)\delta<E$, $e+2\delta<E_s$, and $3/7+6\theta<E_{\rm col}$.
Lemma~\ref{l:feasible} then gives a feasible two-sided program, which
the algorithm reaches if the one-sided search finds no solution.
The returned error is at most $E=e+\min\{\eta_{\rm in},1/180\}$,
where $\eta_{\rm in}$ is the input accuracy parameter.

\emph{Bit complexity.}
By~\eqref{eq:const} and~\eqref{eq:lengths}, $k_Q=O(\eta^{-2})$,
$k_P=O(1+\log(1/\eta))$, and $|G|$ is constant. The two searches
solve at most $n^{k_Q}+n^{k_Q}(m^{k_P}+1)|G|n$ linear programs.
Each has $O(m+n)$ variables and $O(m+n^2)$ constraints. Exact rational
linear programming takes time polynomial in the data size and returns
solutions of polynomial bit length~\cite{schrijver}. In particular,
the security strategies have bit length polynomial in $L$.
The empirical probabilities have denominators $k_Q$ or $k_P$.
The sums, products, and normalization defining $z(Q)$, the scores, and
the LP coefficients give data of bit length polynomial in
$L+\log k_Q+\log k_P=O(L)$. Processing a list takes time polynomial in
its length and $L$. Regret tests and conditioning use exact rational arithmetic.

For $m,n\ge2$, the polynomial factors in the sample lengths are
absorbed by $m^{O(k_P)}n^{O(k_Q)}$. Thus for rational
$0<\eta\le1/180$, if $s_R>4/9+\eta$ in the input orientation,
the bit complexity is
\[
 m^{O(1+\log(1/\eta))}\,n^{O(\eta^{-2})}\operatorname{poly}(L).
\]
If only $s_C$ exceeds $4/9+\eta$, exchange $m$ and $n$ in this bound.
If neither value exceeds the threshold, the crossed minimax test
takes $\operatorname{poly}(L)$ time. The single-action case takes
$\operatorname{poly}(L)$ time as well. In particular, the overall
bit complexity is $(m+n)^{O(\eta^{-2})}\operatorname{poly}(L)$ for
$0<\eta\le1/180$, with absolute implied constants.
\end{proof}

\subsection{The two-sided example and the choice of constants}\label{s:example-constants}

In Example~\ref{ex:mixed}, the row maximin strategy is $w=(0,1)$.
The fixed point implements $x=(1/2,1/2)$ against $y=(1/2,1/2)$, with
$\beta=1/2$ and $p=(1,0)$. Use each column $k_Q/2$ times and row~$1$
all $k_P$ times, so $Q=y$, $P=p$, and $Z=z$.
Since $R_1Q=v$ and $R_2Q=11/20<v-\delta$, we have $I=\{1\}$.
Both columns score $b=1/2$ in the definition of $J_0$ and at
the grid point $t=1/2\in G$, so $J_0=J=\{1,2\}$. The shortfall
in~\ref{S4} vanishes because $Z$ is supported on row~$2$ and $R_2y>g$.
Thus the lists satisfy Lemma~\ref{l:samples}, and conditioning
leaves $p,P,y,Q$ unchanged. The two-sided witness is
\[
 x'=\tfrac23\bigl(\tfrac12(0,1)+\tfrac12(1,0)+\tfrac12(1,0)\bigr)=(2/3,1/3),\qquad
 y'=\tfrac13y+\tfrac23Q=y .
\]
The mass on row~$1$ rises from $1/2$ in $x$ to $2/3$ in $x'$.
This row lies outside the maximin support $\supp w=\{2\}$.
At $(x',y')$ the row payoffs are $2/3$ and $11/20$, so the supported row
regrets are $0$ and $7/60$. The column payoffs are $x'^\top C_1=1/3$
and $x'^\top C_2=2/3$. Both columns are supported, and the larger
supported column regret is $1/3=\beta/(1+\beta)$, the leading term
in~\eqref{eq:c}.

The one-sided search fails for every $Q\in\Delta_2$. Since
$R_2Q=11/20<v-\delta$, a nonempty $I_Q$ forces $\xi=\mathbf e_1$ and
$R_1Q=1/3+2Q_1/3\ge v-\delta$. Thus $Q_1>0$, and column~$1$ has
regret $1>E$ against $\mathbf e_1$. The two-sided witness satisfies
\eqref{eq:lp} with $u=(2/3,0)$, $\gamma=1/3$, $M=2/3$, and $h=(0,0)$.
Both row regrets are below $E_s$, and both column regrets are at most
$1/3<E_{\rm col}$.

\begin{remark}[Choice of the constants]\label{r:constants}
Consider the three row bounds before sampling losses.
They are $1-v$ in the one-sided search, and $v+\lambda-2v\lambda$
for eligible rows and $v+\lambda-v\lambda-g$ for redistributed rows
in the two-sided search. Suppose a fixed floor $g$ is used whenever
$s_R>\varepsilon$, for a target $0<\varepsilon<1/2$.
If $g>\varepsilon$, choose a constant rational row payoff
$s\in(\varepsilon,g)$. This gives $s_R=s$ and a zero denominator
in~\eqref{eq:z}. Hence positivity throughout this branch requires
$g\le\varepsilon$.

If the three estimates are at most $\varepsilon$, then the first implies
$v>1/2$. With this restriction the second implies $\lambda>1/2$,
since $v+\lambda(1-2v)\ge1/2$ for $\lambda\le1/2$. Put
$t=\sqrt{v\lambda}\in(1/2,1)$. Since $v+\lambda\ge2t$, we obtain
$\varepsilon\ge2t-2t^2$ and
$2\varepsilon\ge\varepsilon+g\ge v+\lambda-v\lambda\ge2t-t^2$. Therefore
\[
 \varepsilon\ge\max\{2t-2t^2,\ t-t^2/2\}.
\]
On $[1/2,1]$ the first expression decreases and the second increases.
Their maximum is minimized at their intersection $t=2/3$, where
it equals $4/9$. Thus $4/9$ is the best common bound given by these
estimates. With $v=\lambda=2/3$ and $g=4/9$, the three row bounds are
$1/3$, $4/9$, and $4/9$, respectively.
\end{remark}

\section{Security-dependent approximation}\label{s:curve}

\begin{corollary}\label{c:security-curve}
If either player can secure a payoff of at least $1/2$, a deterministic
polynomial-time algorithm finds a WSNE with error at most $83/200=0.415$.
More generally, let $S=\max\{s_R,s_C\}$ and $\kappa=\sqrt2-1$.
For every fixed rational $\eta>0$, a deterministic polynomial-time
algorithm returns a rational profile for a normalized rational
bimatrix game with error at most
\[
 \min\bigl\{S,\ 1-S+\eta,\ \max\{\kappa,\,2\sqrt S-2S\}+\eta\bigr\}.
\]
\end{corollary}

Figure~\ref{fig:security-bound} shows which term in the minimum governs
the guarantee as the larger security value increases.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{WSNE-security-bound.pdf}
\caption{The security-dependent guarantee for $\eta=1/200$ and
$S=\max\{s_R,s_C\}$. The third term is shown for $S\ge4/9$, where
procedure~(iii) applies. The dots mark the switches in the minimum
at $S\approx0.448$ and $S\approx0.586$.}
\label{fig:security-bound}
\end{figure}

\begin{proof}
Replace $\eta$ by $\min\{\eta,1/100\}$, which only strengthens the
guarantee. Compute the security values and orient the game so that
$s_R=S$. Run (i) and (ii), and run (iii) if $S\ge4/9$. Compare the
actual errors of the returned profiles by rational arithmetic, and
return the first with minimum error, undoing any exchange of the players.

\emph{(i) Error at most $S$.}
Return the crossed minimax profile of Lemma~\ref{l:crossed}.
When $0\le S<4/9$, we have $1-S>S$ and $2\sqrt S-2S\ge S$,
so this profile already meets the minimum in the corollary.

\emph{(ii) Error at most $1-S+\eta$.}
Set $h=\eta/4$ and $k=\lceil d(h)/(2h^2)\rceil$, where $d$ is the integer
function used in~\eqref{eq:lengths}. Then
$\exp(-2kh^2)\le2^{-d(h)}\le h/16$.
Enumerate column lists of length $k$ in lexicographic order. For each
empirical distribution $Q$, let $I'_Q=\{i:R_iQ\ge S-h\}$.
When $I'_Q\ne\varnothing$,
solve the rational feasibility problem
\[
 \xi\in\Delta(I'_Q),\qquad
 \xi^\top(C_\ell-C_j)\le2h \quad (j\in\supp Q,\ \ell\in[n]).
\]
Return $(\xi,Q)$ at the first feasible solution. Supported rows have
regret at most $1-S+h$ since $a(Q)\le1$, and supported columns have
regret at most $2h$. Both bounds are at most $1-S+\eta$.

For existence, take an exact Nash equilibrium $(x_0,y_0)$. Each row in
$\supp x_0$ has payoff $a(y_0)\ge s_R=S$ against $y_0$. Draw $k$ columns
independently from $y_0$. For each such row, Hoeffding's inequality
bounds the probability of falling outside $I'_Q$ by $\exp(-2kh^2)$.
Averaging with weights $(x_0)_i$, the expected $x_0$-mass outside $I'_Q$
is at most $h/16$. Some list in $(\supp y_0)^k$ therefore has
$x_0((I'_Q)^c)<h$, so $\xi=x_0(\cdot\mid I'_Q)$ exists and lies in
$\Delta(I'_Q)$. Every $j\in\supp Q$ is a best response to $x_0$.
Conditioning removes mass $x_0((I'_Q)^c)$, the total variation change
by~\ref{T2}, so the regret perturbation bound~\ref{T4} gives an
increase of at most $2x_0((I'_Q)^c)<2h$. This proves feasibility for
that list.

\emph{(iii) Error at most $\max\{\kappa,2\sqrt S-2S\}+\eta$ when $S\ge4/9$.}
Put $\varsigma=\min\{S,1/2\}$ and $H=2\sqrt{\varsigma}-2\varsigma$.
Since $t\mapsto 2\sqrt t-2t$ decreases on $[4/9,1]$ and equals
$\kappa$ at $1/2$, we have $H=\max\{\kappa,2\sqrt S-2S\}\le4/9$.

Let $\alpha=\eta/100$ and $\omega=\alpha^2$. Use the lower endpoints
from rational bisections on $[0,1]$ to choose $r$ and $B$ with
\[
 \sqrt{\varsigma}-\alpha\le r\le\sqrt{\varsigma},\qquad
 1/\sqrt2-\alpha\le B\le1/\sqrt2 .
\]
The bisections compare squares with $\varsigma$ and $1/2$ and stop
at interval width at most $\alpha$. At $B=1/\sqrt2$, the column bounds
$(1-B)/B$ and $B/(1+B)$ agree at $\kappa$. For the chosen $B$, set
\[
 K=\frac{1-B}{B},\qquad A=2r-2\varsigma,\qquad
 \widetilde H=\max\{K,A\}.
\]
We have $B/(1+B)\le\kappa\le K$ by monotonicity of the two bounds.
Also $K-\kappa=(1/\sqrt2-B)/(B/\sqrt2)\le3\alpha$ because $B>7/10$.
Since $A\le H$, it follows that
\begin{equation}\label{eq:sandwich}
 \widetilde H\le H+3\alpha .
\end{equation}

Run Steps~\ref{alg:one-sided}--\ref{alg:deletion} with a row maximin
strategy $w$ and parameters
\[
 \begin{gathered}
 g=\varsigma-\alpha,\quad \tau=\alpha,\quad
 v=\lambda=r,\quad \delta=\theta=\omega,\\
 E'=\widetilde H+20\alpha,\qquad E_s'=\widetilde H+10\alpha,\qquad
 E_{\rm col}'=K+10\alpha .
 \end{gathered}
\]
Here $(E',E_s',E_{\rm col}')$ replace $(E,E_s,E_{\rm col})$.
The parameters lie in the ranges of Section~\ref{s:algorithm}.
In particular, $s_R-g=S-\varsigma+\alpha\ge\tau$,
$0<E_s'<E'\le4/9+23\alpha<1$, and $0<E_{\rm col}'\le E_s'$.
Use the list lengths in~\eqref{eq:lengths} and the grid
$\{\nu B/q_B:\nu=0,\ldots,q_B\}$ with $q_B=\lceil B/\omega\rceil$.
The grid contains both endpoints and has spacing at most $\omega$.

For the one-sided search, the row bound satisfies
$1-r+\omega\le1/3+2\alpha<2/5<\kappa\le K$, and the column bound
for $\beta>B$ is $K+2\omega\le E'$.

For the two-sided search, use
$0\le\varsigma-r^2=(\sqrt{\varsigma}-r)(\sqrt{\varsigma}+r)\le2\alpha$
and $\omega\le\alpha$. The three bounds in~\eqref{eq:feasible-hyp} satisfy
\begin{equation}\label{eq:curve-bounds}
 \begin{aligned}
 2r-2r^2+(2+r)\omega
 &\le A+4\alpha+3\omega\le E_s'\le E',\\
 2r-r^2-g+2\omega
 &\le A+3\alpha+2\omega\le E_s',\\
 B/(1+B)+6\omega
 &\le K+6\omega\le E_{\rm col}' .
 \end{aligned}
\end{equation}
The deletion hypotheses~\eqref{eq:deletion-hyp} hold because
$\omega/(E'-E_s')=\alpha/10<1$ and
$E_{\rm col}'+\alpha/5\le E_s'+\alpha/5\le E'$.

Lemma~\ref{l:fixed} supplies a witness. If $\beta>B$,
Lemma~\ref{l:large} ensures that a one-sided program is feasible.
If $\beta\le B$, Lemma~\ref{l:feasible} ensures that the two-sided
search succeeds whenever it is reached. Lemmas~\ref{l:one-sided-output}
and~\ref{l:deletion} bound the error of either return by
$E'\le H+23\alpha<H+\eta$.

\emph{Bit complexity.}
The security strategies are computed by rational linear programming.
The list lengths $k,k_Q,k_P$ depend only on $\eta$, and the
grid has at most $\lceil1/\omega\rceil+1$ points. The bisections take
$O(1+\log(1/\alpha))$ iterations using exact rational comparisons.
For fixed $\eta$, the number of lists is polynomial in $m+n$. The
empirical probabilities, scores, LP data, and regret comparisons have
polynomial bit complexity by the same arithmetic as in the proof of
Theorem~\ref{th:main}. This gives polynomial running time.

If $S\ge1/2$, then $H=\kappa$. With $\eta=1/2000$, the bound is at most
$\sqrt2-1+1/2000<83/200$, since $(2829/2000)^2>2$.
\end{proof}

\paragraph{Where the bound is largest.}
For $0<\eta\le1/100$, the curves $S$ and $2\sqrt S-2S+\eta$ meet at
$S_\eta=((1+\sqrt{1+3\eta})/3)^2\in(4/9,1/2)$.
At this point $1-S_\eta+\eta>S_\eta$, so the minimum in
Corollary~\ref{c:security-curve} equals $S_\eta$. Below $S_\eta$ the
first term bounds the minimum by $S$. Above $S_\eta$ the third term
is nonincreasing, so the minimum is at most $S_\eta$. Thus $S_\eta$
is the maximum of the certified bound, giving the peak near $0.448$
in Figure~\ref{fig:security-bound}. As $\eta$ tends to zero, the
peak tends to $4/9$. A uniform guarantee below $4/9$ via this analysis
requires a sharper bound near $S=4/9$, below the range $S\ge1/2$. \\


\begin{thebibliography}{99}
\setlength{\itemsep}{3pt plus 1pt minus 0.5pt}
\bibitem{dfm} A. Deligkas, M. Fasoulakis, and E. Markakis. \href{https://doi.org/10.1137/23M1549237}{A polynomial-time algorithm for $1/2$-well-supported Nash equilibria in bimatrix games}. \emph{SIAM Journal on Computing} 52 (2023), 1083--1096.
\bibitem{liu} Z. Liu. \href{https://arxiv.org/abs/2608.00453}{Support contraction for well-supported Nash equilibria}. arXiv:2608.00453 (2026).
\bibitem{nash} J. F. Nash. \href{https://doi.org/10.1073/pnas.36.1.48}{Equilibrium points in $n$-person games}. \emph{Proceedings of the National Academy of Sciences} 36 (1950), 48--49.
\bibitem{cdt} X. Chen, X. Deng, and S.-H. Teng. \href{https://doi.org/10.1145/1516512.1516516}{Settling the complexity of computing two-player Nash equilibria}. \emph{Journal of the ACM} 56 (2009), article 14.
\bibitem{ks} S. C. Kontogiannis and P. G. Spirakis. \href{https://doi.org/10.1007/s00453-008-9227-6}{Well supported approximate equilibria in bimatrix games}. \emph{Algorithmica} 57 (2010), 653--667.
\bibitem{fgss} J. Fearnley, P. W. Goldberg, R. Savani, and T. B. S{\o}rensen. \href{https://doi.org/10.1007/s00453-015-0029-3}{Approximate well-supported Nash equilibria below two-thirds}. \emph{Algorithmica} 76 (2016), 297--319.
\bibitem{cdf} A. Czumaj, A. Deligkas, M. Fasoulakis, J. Fearnley, M. Jurdzi\'nski, and R. Savani. \href{https://doi.org/10.1007/s00453-018-0465-y}{Distributed methods for computing approximate equilibria}. \emph{Algorithmica} 81 (2019), 1205--1231.
\bibitem{fm} M. Fasoulakis and E. Markakis. \href{https://doi.org/10.1609/aaai.v33i01.33011926}{An improved quasi-polynomial algorithm for approximate well-supported Nash equilibria}. \emph{Proceedings of the AAAI Conference on Artificial Intelligence} 33 (2019), 1926--1932.
\bibitem{lmm} R. J. Lipton, E. Markakis, and A. Mehta. \href{https://doi.org/10.1145/779928.779933}{Playing large games using simple strategies}. In \emph{Proceedings of the 4th ACM Conference on Electronic Commerce}, 2003, 36--41.
\bibitem{ansv} Y. Anbalagan, S. Norin, R. Savani, and A. Vetta. \href{https://arxiv.org/abs/1309.7258}{Polylogarithmic supports are required for approximate well-supported Nash equilibria below $2/3$}. In \emph{Web and Internet Economics (WINE 2013)}, Lecture Notes in Computer Science 8289, Springer, 2013, 15--23.
\bibitem{large} Y. Anbalagan, H. Huang, S. Lovett, S. Norin, A. Vetta, and H. Wu. \href{https://doi.org/10.4230/LIPIcs.APPROX-RANDOM.2015.78}{Large supports are required for well-supported Nash equilibria}. In \emph{APPROX/RANDOM 2015}, LIPIcs 40, 78--84.
\bibitem{cfj14} A. Czumaj, M. Fasoulakis, and M. Jurdzi\'nski. \href{https://arxiv.org/abs/1407.3004}{Approximate well-supported Nash equilibria in symmetric bimatrix games}. In \emph{Algorithmic Game Theory (SAGT 2014)}, Lecture Notes in Computer Science 8768, Springer, 2014, 244--254.
\bibitem{cfj17} A. Czumaj, M. Fasoulakis, and M. Jurdzi\'nski. \href{https://www.ifaamas.org/Proceedings/aamas2017/pdfs/p1514.pdf}{Zero-sum game techniques for approximate Nash equilibria}. In \emph{Proceedings of AAMAS 2017}, 1514--1516.
\bibitem{dfmne} A. Deligkas, M. Fasoulakis, and E. Markakis. \href{https://doi.org/10.4230/LIPIcs.ESA.2022.41}{A polynomial-time algorithm for $1/3$-approximate Nash equilibria in bimatrix games}. In \emph{30th Annual European Symposium on Algorithms (ESA 2022)}, LIPIcs 244, 2022, 41:1--41:14.
\bibitem{lili} D. Li and H. Li. \href{https://arxiv.org/abs/2610.05317}{A simple algorithm breaking the $1/3$ barrier for approximate Nash equilibria in bimatrix games}. arXiv:2610.05317 (2026).
\bibitem{rubinstein} A. Rubinstein. \href{https://arxiv.org/abs/1606.04550}{Settling the complexity of computing approximate two-player Nash equilibria}. In \emph{Proceedings of FOCS 2016}, 258--265.
\bibitem{fsquery} J. Fearnley and R. Savani. \href{https://doi.org/10.1145/2956579}{Finding approximate Nash equilibria of bimatrix games via payoff queries}. \emph{ACM Transactions on Economics and Computation} 4 (2016), article 25.
\bibitem{goos} M. G\"o\"os and A. Rubinstein. \href{https://doi.org/10.1109/FOCS.2018.00045}{Near-optimal communication lower bounds for approximate Nash equilibria}. In \emph{Proceedings of FOCS 2018}, 397--403.
\bibitem{kakutani} S. Kakutani. \href{https://doi.org/10.1215/S0012-7094-41-00838-4}{A generalization of Brouwer's fixed point theorem}. \emph{Duke Mathematical Journal} 8 (1941), 457--459.
\bibitem{hoeffding} W. Hoeffding. \href{https://doi.org/10.1080/01621459.1963.10500830}{Probability inequalities for sums of bounded random variables}. \emph{Journal of the American Statistical Association} 58 (1963), 13--30.
\bibitem{schrijver} A. Schrijver. \emph{Theory of Linear and Integer Programming}. Wiley, 1986.
\end{thebibliography}
\end{document}